\pdfoutput=1
\documentclass[11pt]{extarticle}

\usepackage[left=1in,right=1in,top=1in,bottom=1.3in]{geometry}
\usepackage{amsmath,amssymb,amsthm,indentfirst,xcolor}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage[english]{babel}
\usepackage[breaklinks,backref=page]{hyperref}
\usepackage{cleveref}
\hypersetup{
    colorlinks=true,
    urlcolor=orange,
    linkcolor=orange,
    citecolor=orange,
    filecolor=orange,
    menucolor=orange,
    pdftitle={A lower bound for the diagonal online Ramsey number of paths}
}

\renewcommand*{\backref}[1]{}
\renewcommand*{\backrefalt}[4]{%
    \ifcase #1 \textcolor{orange}{Not cited.}%
    \or $\uparrow$#2%
    \else $\uparrow$#2%
    \fi%
}
\let\OLDthebibliography\thebibliography
\renewcommand\thebibliography[1]{%
    \OLDthebibliography{#1}%
    \setlength{\parskip}{0pt}%
    \setlength{\itemsep}{0pt plus 0.3ex}%
}

\newtheorem{Theorem}{Theorem}
\newtheorem{Lemma}{Lemma}
\theoremstyle{definition}
\newtheorem{Strategy}{Strategy}
\newtheorem{Remark}{Remark}
\crefname{Theorem}{theorem}{theorems}
\Crefname{Theorem}{Theorem}{Theorems}
\crefname{Lemma}{lemma}{lemmas}
\Crefname{Lemma}{Lemma}{Lemmas}
\crefname{Strategy}{strategy}{strategies}
\Crefname{Strategy}{Strategy}{Strategies}
\crefname{Remark}{remark}{remarks}
\Crefname{Remark}{Remark}{Remarks}

\newcommand{\N}{\mathbb N}
\newcommand{\sm}{\!\setminus\!}
\newcommand{\on}{\tilde r}

\title{A lower bound for the diagonal online Ramsey number of paths}
\author{Arsenii Sagdeev\thanks{Karlsruhe Institute of Technology, Karlsruhe, Germany, \href{mailto:sagdeevarsenii@gmail.com}{\tt sagdeevarsenii@gmail.com}.}}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We prove that the diagonal online Ramsey number of the path on $n$ vertices satisfies
$\on(P_n)\ge~\frac52n-o(n)$.
This improves the previously known asymptotic lower bound $2n-O(1)$ and matches the leading term in the prediction of Cyman, Dzido, Lapinskas, and Lo.
%Our Painter strategy limits the number of vertices remaining after a prescribed number of rounds of simultaneous leaf deletion in the red graph.
%The proof uses two elementary estimates relating this number to the effect of adding an edge and to the vertex-cover number of the edges that increase it.
\end{abstract}

\noindent
{\small
\textbf{AI disclosure.} ChatGPT-6 Astra found the proof on 4 Oct 2026. Both this model and the newer ChatGPT-6.2 Astra could not push the lower bound further or improve the existent upper bound by a constant factor. The text of this note was written entirely by ChatGPT-6 Astra. The author's contribution is limited to prompting, encouraging, and writing this disclosure note. The author currently has no intention to prepare this text for journal submission, at least not before the leading term is determined asymptotically. The author will test future models on this problem and will update this submission if better bound will be found.}

\section{Introduction}
\label{sec:intro}

For finite graphs $G$ and $H$, consider the game played by Builder and Painter on the infinite complete graph $K_{\N}$. In each round, Builder selects a previously unselected edge and Painter colors it red or blue. The game ends when a red copy of $G$ or a blue copy of $H$ appears. Builder tries to finish the game as soon as possible, while Painter tries to delay this. The \textit{online Ramsey number} $\on(G,H)$ is the minimum number of rounds in which Builder can guarantee a win. We write $\on(G)=\on(G,G)$ and denote by $P_n$ the path on $n$ vertices. This game was introduced by Beck~\cite{Beck}, see also Kurek and Ruci\'nski~\cite{KR}.

Paths are among the most extensively studied targets in this game. Grytczuk, Kierstead, and Pra\l at~\cite{GKP} proved the general bounds, valid for $n\ge2$,
\begin{equation}\label{eq:classical}
    2n-3\le \on(P_n)\le 4n-7,
\end{equation}
and, together with subsequent computations of Pra\l at~\cite{Pralat08,Pralat12}, determined several small values. In contrast to these exact computations, to the best of our knowledge the leading constants in the general diagonal bounds~\eqref{eq:classical} have remained unchanged since 2008.

There has been substantial progress in the off-diagonal case. Cyman, Dzido, Lapinskas, and Lo~\cite{CDLL} determined $\on(P_3,P_n) = \lceil5(n-1)/4 \rceil$ for $n \ge 3$ and obtained asymptotically tight bounds $\on(P_4,P_n) = 7n/5+\Theta(1)$; the exact formula $\on(P_4,P_n) = \lceil7n/5\rceil-1$ for $n \ge 4$ was subsequently proved independently by Bednarska-Bzd\k{e}ga~\cite{BB} and Zhang and Zhang~\cite{ZZ}. Combining the upper bound of Bednarska-Bzd\k{e}ga~\cite{BB} with the lower bound of Mond and Portier~\cite{MP} gives $\on(P_k,P_n)=(\frac53+o(1))n$ whenever $10\le k=o(n)$. Adamska and Adamski~\cite{AA} extended this conclusion to $k=9$. These results do not improve the leading constants in~\eqref{eq:classical}.

Cyman, Dzido, Lapinskas, and Lo~\cite[Conjecture~8]{CDLL} conjectured, in particular, that $\on(P_n)=\lceil5(n-1)/2\rceil-3$ for $n\ge5$. Although their more general off-diagonal conjecture was disproved by Mond and Portier~\cite{MP}, the diagonal prediction remains open. In the present paper, we prove asymptotically matching lower bound.

\begin{Theorem}\label{thm:main}
    For every integer $n\ge3$,
    \begin{equation*}\label{eq:main}
        \on(P_n)\ge \frac52n-2\sqrt n-6.
    \end{equation*}
    In particular, $\displaystyle\liminf_{n\to\infty}\on(P_n)/n\ge5/2$.
\end{Theorem}

Our strategy belongs to the $\mathcal F$-blocking framework of Cyman, Dzido, Lapinskas, and Lo~\cite{CDLL}: Painter accepts an edge in red unless it violates a prescribed monotone restriction on the red graph. Degree restrictions and vertex-cover counting already appear in Grytczuk, Kierstead, and Pra\l at~\cite[Proposition~3.1]{GKP}. Here the restriction concerns the number of vertices surviving a fixed number of rounds of leaf deletion, rather than the maximum degree or the longest path. We describe the strategy in \Cref{sec:strategy}, prove the necessary graph-theoretic estimates in \Cref{sec:pruning}, and complete the proof in \Cref{sec:proof}.

\section{Painter's strategy}
\label{sec:strategy}

We emphasize that the lower bound $\on(P_n) \ge 2n-3$ from \eqref{eq:classical} is almost trivial: the Painter colors the first $n-2$ edges in red and all the others in blue, this strategy avoids monochromatic copies of $P_n$ during the first $2n-4$ rounds. Nonetheless, no asymptotically better strategy was found since 2008. Here we present such a strategy yielding a larger constant in the leading term.

All graphs are finite and simple unless stated otherwise. We write $e(G)$ for the number of edges of a graph $G$, $d_G(v)$ for the degree of a vertex $v$, and $G[A]$ for the subgraph induced by $A\subseteq V(G)$. A \textit{vertex cover} meets every edge, and $\tau(G)$ denotes its minimum size. In particular, $\tau(P_n)=\lfloor n/2\rfloor$.

Following the game notation in~\cite{MP}, let $R(t)$ and $B(t)$ be the red and blue graphs after precisely $t$ rounds, with $R(0)$ and $B(0)$ empty. Both graphs may be regarded as having all vertices selected so far, including isolated vertices. Before considering a new edge, we also include its endpoints. This convention will not affect any positive-depth pruning count below.

For a graph $G$, define
\begin{equation*}\label{eq:pruning}
    S_0(G)=V(G),\qquad
    S_{i+1}(G)=\{v\in S_i(G):d_{G[S_i(G)]}(v)\ge2\},
    \qquad s_i(G)=|S_i(G)|.
\end{equation*}
Thus $S_i(G)$ is obtained by $i$ rounds of simultaneous deletion of isolated vertices and leaves. This is the usual peeling procedure for the $2$-core, stopped after $i$ rounds; see Seidman~\cite{Seidman} for the core framework and iterative deletion. No vertices or edges are actually removed from the game board. Adding isolated vertices to $G$ does not change $S_i(G)$ for $i\ge1$. Moreover, the sets are monotone under adding edges, and
\begin{equation}\label{eq:path-pruning}
    s_d(P_n)=\max\{n-2d,0\}.
\end{equation}

Fix integers $d\ge1$ and $n\ge2d+1$. We use the following strategy throughout the game.

\begin{Strategy}\label{str:pruning}
    In round $t$, when Builder selects an edge $e$, Painter colors $e$ red if
    \begin{equation}\label{eq:rule}
        s_d(R(t-1)+e)\le n-2d-1,
    \end{equation}
    and blue otherwise.
\end{Strategy}

The invariant $s_d(R(t))\le n-2d-1$, monotonicity, and~\eqref{eq:path-pruning} show that a red $P_n$ never appears. Hence it remains to bound the number of rounds required to create a blue $P_n$. More precisely, we will prove the following statement.

\begin{Theorem}\label{thm:parameter}
    For integers $d\ge1$ and $n\ge2d+1$,
    \begin{equation}\label{eq:parameter}
        \on(P_n)\ge
        2n-4d-1+
        \left(1-\frac1{2d}\right)\left\lfloor\frac n2\right\rfloor.
    \end{equation}
\end{Theorem}

\Cref{thm:main} follows by choosing $d=\lceil\sqrt n/4\rceil$. The choice of a growing pruning depth $d$ is essential to obtain the coefficient $5/2$ from~\eqref{eq:parameter}.

\section{Two estimates for leaf deletion}
\label{sec:pruning}

We first record a structural observation. For every $i\ge0$, the deleted vertices $V(G)\sm S_i(G)$ induce a forest, and each component of this forest has at most one edge to $S_i(G)$. Indeed, no vertex of a cycle is ever deleted. Also, if the endpoints of a path belong to $S_i(G)$, then all its internal vertices belong to $S_i(G)$, by induction through the first $i$ deletion rounds. Two attachments of a deleted tree would therefore give either a cycle through deleted vertices or a path with surviving endpoints and deleted internal vertices, a contradiction.

\begin{Lemma}\label{lem:increment}
    If $e$ is a nonedge of a graph $G$ and $d\ge1$, then
    \begin{equation*}\label{eq:increment}
        0\le s_d(G+e)-s_d(G)\le2d.
    \end{equation*}
\end{Lemma}

\begin{proof}
    The lower bound follows from monotonicity. Put $H=G+e$, and, for $i\ge0$, let
    $A_i=S_i(G)$, $B_i=S_i(H)$, and $D_i=B_i\sm A_i$.
    We show that $|D_{i+1}|\le|D_i|+2$.

    Let $c$ be the number of components of $G[D_i]$, and let $b$ be the number of edges of $G$ between $D_i$ and $A_i$. By the structural observation, $G[D_i]$ is a forest and each component has at most one edge to $A_i$, so $b\le c$. Let $p$ and $q$ be the numbers of endpoints of $e$ in $A_i$ and $D_i$, respectively; thus $p+q\le2$.

    A vertex in $A_i\sm A_{i+1}$ that belongs to $B_{i+1}$ must have an additional incident edge from $D_i$, or be an endpoint of $e$. There are at most $b+p$ such vertices. On the other hand, each tree component of $G[D_i]$, having at most one attachment to $A_i$, contains a vertex of degree at most one in $G[B_i]$. Choose one such vertex in each component. At most $q$ of the chosen vertices are incident to $e$, so at least $c-q$ vertices of $D_i$ are absent from $B_{i+1}$. Consequently,
    \[
        |D_{i+1}|\le |D_i|+(b+p)-(c-q)\le |D_i|+2.
    \]
    Since $D_0=\varnothing$, induction gives $|D_d|\le2d$.
\end{proof}

For $d\ge1$, let $F_d(G)$ be the graph on $V(G)$ whose edges are precisely the nonedges $e$ of $G$ satisfying $s_d(G+e)>s_d(G)$. The next lemma bounds the vertex-cover number of these edges in terms of the size of $G$ and its surviving set.

\begin{Lemma}\label{lem:cover}
    For every graph $G$ and integer $d\ge1$,
    \begin{equation*}\label{eq:cover}
        e(G)\ge s_d(G)+\left(1-\frac1{2d}\right)\tau(F_d(G)).
    \end{equation*}
\end{Lemma}

\begin{proof}
    Put $A=S_d(G)$ and $\alpha=1-1/(2d)$. We construct a vertex cover $W$ of $F_d(G)$ such that $e(G)-|A|\ge\alpha|W|$.

    Consider a connected component $C$ of $G$. If $V(C)\cap A\ne\varnothing$, put $V(C)\sm A$ into $W$. If $V(C)\cap A=\varnothing$ and $|V(C)|\ge2d$, put all of $V(C)$ into $W$. In the remaining case, $C$ is a tree on fewer than $2d$ vertices. Choose a center $c_C$ of $C$, and put $V(C)\sm\{c_C\}$ into $W$. Here a center is a vertex of minimum eccentricity. The radius of a tree is half its diameter, rounded up, so every vertex of this last component is at distance at most $d-1$ from $c_C$.

    We verify that $W$ covers $F_d(G)$. Vertices outside $W$ belong to $A$ or are chosen centers of small tree components. Adding an edge between two vertices of $A$ does not change any of the first $d$ surviving sets, since both endpoints already survive these rounds. Next, consider an edge from a chosen center $c_C$ to a vertex of $A$. Rooted at $c_C$, the tree $C$ has height at most $d-1$. Deleting from its leaves towards the root removes all of $C$ within $d$ rounds, even if its new neighbor is kept permanently. The endpoint in $A$ already survives the first $d$ rounds, so the new attachment does not affect deletion in its original component. Finally, an edge between two chosen centers joins distinct tree components into a tree of diameter at most $2d-1$, which disappears within $d$ rounds. Thus no nonedge with both endpoints outside $W$ belongs to $F_d(G)$.

    It remains to show, for every component $C$, that
    \begin{equation}\label{eq:component}
        e(C)-|V(C)\cap A|\ge\alpha|V(C)\cap W|.
    \end{equation}
    Suppose first that $C$ meets $A$, and put $t=|V(C)\sm A|=|V(C)\cap W|$. If $C$ contains a cycle, then $e(C)\ge|V(C)|$, which gives~\eqref{eq:component}. Otherwise $C$ is a tree. Since some vertices survive all $d$ rounds, at least two vertices are deleted in each of these rounds. Hence $t\ge2d$ and
    \[
        e(C)-|V(C)\cap A|=t-1\ge\left(1-\frac1{2d}\right)t.
    \]
    If $C$ does not meet $A$, then $C$ is a tree. For $v=|V(C)|\ge2d$, we have $e(C)=v-1\ge\alpha v$ and $V(C)\subseteq W$. For $v<2d$, we have $e(C)=v-1=|V(C)\cap W|$. This proves~\eqref{eq:component} in every case. Summing over the components and using $\tau(F_d(G))\le|W|$ completes the proof.
\end{proof}

\section{Proof of the lower bound}
\label{sec:proof}

\begin{proof}[Proof of \Cref{thm:parameter}]
    Let Painter follow \Cref{str:pruning}, and suppose Builder wins after $N$ rounds. As observed above, the winning path is blue. Write $R=R(N)$, $B=B(N)$, and $a=s_d(R)\le n-2d-1$.

    Let $e$ be any blue edge, and let $t$ be the round in which it was selected. Its rejection by~\eqref{eq:rule} gives $s_d(R(t-1)+e)\ge n-2d$. Since the red graph only grows, monotonicity implies
    \begin{equation}\label{eq:persistence}
        s_d(R+e)\ge n-2d>a.
    \end{equation}
    In particular, $B$ is a subgraph of $F_d(R)$. The blue $P_n$ therefore gives $\tau(F_d(R))\ge\lfloor n/2\rfloor$. Also, \Cref{lem:increment} and~\eqref{eq:persistence} imply $a\ge n-4d$. Applying \Cref{lem:cover}, we obtain
    \[
        e(R)\ge n-4d+
        \left(1-\frac1{2d}\right)\left\lfloor\frac n2\right\rfloor.
    \]
    There are at least $n-1$ blue edges. Since every round adds exactly one edge, $N=e(R)+e(B)$, and~\eqref{eq:parameter} follows. See also~\cite[Proposition~13]{CDLL} for a similar argument.
\end{proof}

\begin{proof}[Proof of \Cref{thm:main}]
    For $n\ge3$, take $d=\lceil\sqrt n/4\rceil$, which satisfies $n\ge2d+1$. By \Cref{thm:parameter},
    \[
        \on(P_n)\ge
        \frac52n-\frac{n}{4d}-4d-\frac32
        \ge \frac52n-2\sqrt n-6,
    \]
    as required.
\end{proof}

\begin{Remark}\label{rem:ceiling}
    The coefficient $5/2$ cannot be improved using \Cref{str:pruning}, regardless of the choice of $d$. Indeed, for $n\ge4$ and $n\ge2d+1$, Builder can first construct a red path $v_1\dots v_{n-1}$. Next, attach $\lfloor n/2\rfloor-1$ new leaves at $v_2$, and let $W$ consist of these leaves and $v_1$. These edges are all red: the path respects the cap, and the extra leaves change none of its positive-depth pruning counts. Every edge from $W$ to a vertex of red degree zero is then blue, since a red answer would create a red $P_n$. Builder reveals an alternating path between $W$ and $\lceil n/2\rceil$ new vertices, obtaining a blue $P_n$ in a total of $2n+\lfloor n/2\rfloor-4$ rounds. This is a limitation of the stated family of Painter strategies, not an upper bound for the unrestricted game.
\end{Remark}

\end{document}